\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Harary-Kainen-Schwenk conjecture on the crossing number of toroidal grids},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\cross}{cr}
\newcommand{\grid}{C_m\mathbin{\square}C_n}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\allowdisplaybreaks[1]

\title{The Harary--Kainen--Schwenk conjecture on the
crossing number of toroidal grids}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove that the ordinary crossing number of the Cartesian product
of two cycles of lengths \(3\le m\le n\) is \((m-2)n\).
The proof uses the pairs of fundamental cycles that meet only at
their common vertex. At such vertices, pairing paths over
\(\mathbb F_2\) bounds how many can reach prescribed pieces of two
other cycles. We sum the resulting inequalities in two ways. Positive
weights on the cycles allow us to assign individual crossings without
repetition on short cyclic intervals. On longer intervals we count
every use of a crossing in both directions. Two obstructions involving
three cycles of each family give complementary bounds when few cycles
within a family intersect. Together these estimates yield a cubic
inequality that rules out a minimal counterexample for \(m\ge21\).
For \(m\le20\) an exact calculation over 154 dimension pairs leaves
eight possibilities. Each requires at least four components in an
intersection graph that has at most three.
\end{abstract}


\section{Introduction}

The graph \(\grid\) embeds on the torus as a rectangular grid with
opposite sides identified. In the plane one can draw it by placing
the \(m\) copies of \(C_n\) on concentric circles. Closing each
of the \(n\) transverse paths into a cycle then costs \(m-2\)
crossings. In 1973 Harary, Kainen and Schwenk~\cite{HKS} conjectured
that no plane drawing improves on this count.

\begin{theorem}\label{thm:main}
For every pair of integers \(3\le m\le n\),
\[
                 \cross(\grid)=(m-2)n .
\]
\end{theorem}

Here \(C_j\) is the simple cycle of length \(j\), \(\square\) denotes
the Cartesian product, and \(\cross\) is the ordinary crossing number.
There is no bound on the number of crossings on an edge.

The known cases include \(m\le7\), with the case \(m=7\) due to
Adamsson and Richter~\cite{AdamssonRichter}. See
\cite[Section~3.1.1]{CHN} for the history of the small dimensions.
Glebsky and Salazar~\cite{GS} proved the formula for
\(n\ge m(m+1)\) and gave the improvement
\(n\ge(m+1)(m+2)/2\) in Section~9 of their author manuscript.
Thus for each fixed \(m\) the remaining range was finite, but it
included grids with both dimensions arbitrarily large.
Felsner, Knauer, Kogo and Miraftab~\cite{FKKM} obtained the formula
for the \(1\)-planar crossing number, where each edge has at most one
crossing. The lower bound for that class leaves open the possibility
that concentrating many crossings on a few edges saves crossings
elsewhere.

\subsection*{How the two families interact}

Call the \(n\) copies of \(C_m\) red and the \(m\) copies of
\(C_n\) blue. These are the \emph{fundamental cycles}. A red and
a blue cycle always share one vertex.
We call the pair a \emph{contact} if they have no other point in common.
To see the role of contacts, start with a count of one crossing for
each of the \(mn\) mixed pairs. Each contact saves one, whereas each
mixed crossing beyond the first and each crossing within a color
increases the count. We must show that the net saving is at most \(2n\).

Deleting one fundamental cycle at a time forces every such cycle
of a minimal counterexample to have a contact. For example, if
a blue cycle meets a red cycle only at their common vertex, removing
this vertex from the blue cycle leaves a path visiting all the other
red cycles in one component of the complement of the first.
This observation lets us use the paths leaving a contact even when
a fundamental cycle crosses itself.

Our path estimates build on the three-cycle arrangements of
Adamsson and Richter~\cite{AdamssonRichter} and Glebsky and
Salazar~\cite[Lemmas~10 and~11]{GS}, where we follow the numbering
of the author manuscript. Salazar and
Ugalde~\cite[Lemma~3]{SU} used an auxiliary graph on paths through
three consecutive cycles and a Tur\'an bound on that graph. In
Section~\ref{sec:paths} we allow both end cycles to intersect the
central one and each other. A parity argument bounds independent
sets in terms of the numbers of connected pieces needed to contain
the two sets of path ends. Its essential feature is a cancellation
of all intersections between the two paths of the \emph{same} contact.

We use this local bound twice. In Section~\ref{sec:weights} we choose
the two ends separately for each group of contacts. Weights on the
cycles ensure that a crossing used in one group cannot be used in a
second. This restricts both the aspect ratio and the number of
components in each intersection graph. In Section~\ref{sec:sums}
we instead prescribe the distances to the two ends and sum over all
centers. Here a crossing may occur many times. Counting these
multiplicities gives useful upper bounds on the number of contacts
when many pairs within a color intersect.

The complementary estimates come from six cycles at a time
(Sections~\ref{sec:six} and~\ref{sec:triples}). In particular,
if both color classes contain many disjoint triples, many mixed pairs
must cross at least three times. Sections~\ref{sec:large}
and~\ref{sec:small} combine the estimates. The proof uses no
previously settled case of the conjecture. Appendix~\ref{sec:program}
gives the complete integer calculation for the finite range.

\section{Drawings and minimality}\label{sec:minimal}

In a drawing, vertices are distinct points and edges are simple arcs
avoiding all vertices other than their ends. Intersections away from
vertices are finitely many transverse double points of edge interiors.
Each such point counts once. We allow crossings between adjacent edges
and repeated crossings of a pair of edges. We regard each fundamental
cycle as parametrized by a circle, so its two passages at a
self-crossing are distinguished.

We may take the drawing to be polygonal without increasing the count.
Temporarily make every crossing a vertex. Reserve disjoint short
initial arcs at all edge ends of this planarization, allowing their
prescribed common endpoints. By compactness of the remaining arcs,
each vertex has a small closed square about it meeting the graph only
on the reserved arcs incident with that vertex. Take the squares
disjoint. On each initial arc use its last point in its square,
going away from the vertex, as the exit. The closed arcs between exits
are disjoint compact sets with interiors outside the squares. Replace
them in disjoint neighborhoods by simple polygonal paths with the
same ends and interiors still outside the squares. Indeed, one can
start with a short outward segment at each exit, use polygonal
connectivity of the local exterior there, and follow the rest of the
arc through a finite chain of balls in the open exterior. Erasing
loops gives a simple path. In an original vertex square join the exits
radially to the center. In a crossing square join the prescribed
pairs with one crossing if they alternate and none otherwise. This
last construction can be made polygonal by mapping the square
piecewise linearly to a convex polygon with the exits at corners.

Use vertices \((i,j)\in\mathbb Z_n\times\mathbb Z_m\). Two vertices
are adjacent if they agree in one coordinate and differ by \(\pm1\)
in the other. Write \(R_i\) for the red cycle with first coordinate
\(i\), and \(B_j\) for the blue cycle with second coordinate \(j\).

\subsection{The upper bound and the deletion inequalities}

Draw the \(B_j\) on concentric circles of strictly increasing radii
in the order \(j=0,\ldots,m-1\). Put the vertices of \(R_i\) at
angle \(2\pi i/n\) and use radial segments between successive circles.
To close \(R_i\), use an arc of strictly increasing radius from the
innermost circle to the outermost, at angle
\[
           2\pi i/n+\frac{\pi}{2n}\sin(\pi t),
\]
where \(t\) is the fraction of the radial distance traversed.
The closing arcs lie in disjoint sectors, miss the radial segments
in their interiors and cross each intermediate circle exactly once.
This gives the upper bound in Theorem~\ref{thm:main}.

Suppose the lower bound fails. Fix a failing pair with \(m+n\)
minimum, ordering the dimensions after each deletion, and fix a
polygonal drawing with \(c<(m-2)n\) crossings. Write
\[
 N=mn,\qquad D=2n+1,\qquad
 \rho=\begin{cases}1&\text{if }m=n,\\3&\text{if }m<n.\end{cases}
\]
Thus \(N-c\ge D\). The \emph{incidence} of a cycle is the number of
distinct crossing points on its edges, counting a self-crossing once.
Let \(r_i,b_j\) denote the incidences of \(R_i,B_j\), respectively.
Then
\begin{equation}\label{eq:incidence}
             r_i\le m-\rho,\qquad b_j\le n-1 .
\end{equation}

Indeed, for \(n\ge4\), delete the edges of \(R_i\) and suppress
the resulting degree-two vertices. At each such vertex concatenate
the two incident blue edges. If a concatenation crosses itself,
take a simple path between its ends in its planarization and round
the turns in small disks. There is no third strand at a self-crossing
and only the two joined half-edges remain at a suppressed vertex.
This produces a drawing of \(C_m\square C_{n-1}\) with at most
\(c-r_i\) crossings. For \(n>m\) the proposed value drops by \(m-2\).
For \(n=m\) it drops by \(m\), since the new value is \((m-3)m\).
By minimality \(r_i\) is strictly smaller than the drop. Deleting
\(B_j\) when \(m\ge4\) gives a drop of \(n\). When \(m=3\) we have
\(b_j\le c<n\) directly, and for \(m=n=3\) also \(r_i\le c<3\).
This proves \eqref{eq:incidence} without using a cycle of length two.

\subsection{Crossing counts and parity}

Let \(x_{ij}\) count crossings of edge interiors between \(R_i\)
and \(B_j\). With \(t_+=\max(t,0)\), put
\[
\begin{aligned}
 U&=\sum_{i,j}x_{ij}, & S&=\#\{(i,j):x_{ij}=0\},\\
 E&=\sum_{i,j}(x_{ij}-1)_+, & Q&=N-U=S-E .
\end{aligned}
\]
Thus \(U\) counts mixed crossings, \(S\) counts contacts and \(E\)
counts the excess over one crossing on each noncontact pair.
Let \(R\) and \(B\) count crossings between distinct red cycles and
between distinct blue cycles, respectively. Let \(X\) and \(Y\)
be \emph{twice} the numbers of unordered intersecting pairs of
distinct red and distinct blue cycles. This normalization keeps track
of the crossings forced by parity.

We recall the parity rule in the form needed below. In the complement
of a closed polygonal walk the parity of the number of intersections
of a generic ray to infinity with the walk is locally constant.
It changes on crossing a single regular strand. To see this, take
the ray direction parallel to no segment, with the vertices of the
planarization at distinct heights perpendicular to the ray. Moving
the ray past a vertex away from the starting point changes the count
by \(0\) or \(\pm2\) for each passage. Thus the parity extends across
the exceptional rays. In particular a transverse path avoiding the
singular points and joining two points of the same complementary
component has evenly many intersections. Two mutually transverse
closed walks intersect evenly, counting passages with multiplicity.
For walks sharing a grid vertex, reconnect their exits in a tiny
disk. The common vertex contributes one modulo two precisely when
their half-edges alternate. At a contact the two half-edges of
one color are therefore consecutive.

It follows that \(R,B,X,Y\) are even and \(R\ge X,\ B\ge Y\).
Since
\[
 c\ge U+R+B,\qquad
 \sum_i r_i\ge U+2R,\qquad \sum_j b_j\ge U+2B,
\]
we obtain from \eqref{eq:incidence}
\begin{equation}\label{eq:budget}
 Q\ge\max\{2R+\rho n,\ 2B+m,\ R+B+D\},\qquad S=Q+E\le N .
\end{equation}
All omitted contributions from self-crossings are nonnegative.

\subsection{Rows and complementary components}\label{sec:faces}

For arguments symmetric in the two colors choose one family as
\emph{rows} and the other as \emph{columns}. There are \(v\) rows
of length \(u\). Use \(H,J\) for the numbers of crossings between
distinct rows and between distinct columns, and \(x,y\) for the
corresponding doubled pair counts. We use the following conventions
throughout.
\[
\begin{array}{c|cc|cc|cc|c}
\text{rows}&v&u&H&J&x&y&\sigma\\ \hline
\text{red}& n&m&R&B&X&Y&\rho\\
\text{blue}&m&n&B&R&Y&X&1
\end{array}
\]
The column edges joining row \(i\) to row \(i+1\) form \emph{bundle}
\(i\), with labels in \(\mathbb Z_v\). By \eqref{eq:incidence} each
row has incidence at most \(u-\sigma\).

Let \(k_{IJ}\) count crossings between distinct rows \(I,J\).
Write \(d_I\) for the number of other rows meeting \(I\) and \(s_I\)
for its number of contacts. The \(u-s_I\) noncontact columns use at
least one mixed crossing each at \(I\). Hence
\begin{equation}\label{eq:contacts}
         s_I\ge \sigma+\sum_{J\ne I}k_{IJ}\ge \sigma+2d_I .
\end{equation}
In particular every row has a contact. Removing its vertex from the
contact column leaves a connected set avoiding \(I\) and visiting
every other row.

Suppose that some row is disjoint from \(I\). All columns in contact
with \(I\), punctured at their contact vertices, visit this same
connected disjoint row. They therefore lie in one component \(F_I\)
of the plane minus the entire image of \(I\). Every row disjoint
from \(I\) is contained in \(F_I\), and every other row meets \(F_I\).
For red rows these components exist since
\(d_I\le (m-1)/2<n-1\). We will first use the red components to bound
\(n\), and only then use the analogous assertion for blue rows.

\section{Paths through a row}\label{sec:paths}

\subsection{Pairing the ends}

Choose \(t>0\) contacts on a row \(I\). From each contact take
two paths, called \emph{arms}, along its column in opposite directions.
Each stops at another grid vertex before returning to the contact,
and the two share no graph edge. Label one arm minus and the other
plus. Assign the remote ends of the minus arms to \(a\) pieces and
those of the plus arms to \(b\) pieces, each end lying on its assigned
piece. A piece is a path-connected finite union of subarcs of the
drawing, possibly with some endpoints omitted.

\begin{lemma}\label{lem:parity}
Suppose the pieces avoid \(I\), pieces of opposite signs are disjoint,
and each arm avoids all pieces of the opposite sign. Suppose also
that opposite arms from different contacts are disjoint. Then
\[
                        t\le 2(a+b-1).
\]
\end{lemma}

\begin{proof}
Discard unused pieces. Replace each remaining piece by a compact
connected subset containing its assigned ends. This can be done by
joining one such end to the others by paths in the piece, or by
keeping a singleton for a single end. The paths can be taken
polygonal by following subarcs of the planarization. This operation
gives positive distance from \(I\) even for a piece originally
accumulating on \(I\).

In the planarization of \(I\) take a tree spanning the selected
contacts. A sufficiently thin closed neighborhood \(\Delta\) of
the tree is a disk, as one sees by attaching the disks and strips
at successive leaves. It misses the pieces and meets the arms only
in short initial segments. Indeed the remaining compact portions of
the arms miss the tree. At each contact the two exits on
\(\partial\Delta\) are consecutive among the chosen exits. At a
degree-two vertex of the tree this follows from nonalternation at
the contact, and at a leaf there is only one tree strip. A single
vertex poses no restriction. Cut the boundary order between two
pairs and number the pairs \(1,\ldots,t\) in order. This order
may differ from their order on the parameter circle of \(I\).

The two assignments partition the contacts into minus groups and
plus groups. In \(\Ftwo^t\) let \(V\) consist of vectors having
even sum on every group of both partitions. The two sums of the
systems of equations are identical. Thus
\begin{equation}\label{eq:rank}
                         \dim V\ge t-a-b+1 .
\end{equation}
We show that \(V\) is self-orthogonal for the ordinary dot product.

Take \(\xi,\eta\in V\). Within each minus group, pair the minus
exits selected by \(\xi\), and similarly within each plus group
pair the plus exits selected by \(\eta\). Join paired exits outside
\(\Delta\) along their arms and a path on their assigned piece.
Inside \(\Delta\) join the same pairs by chords in a convex model of
the disk, with the boundary points in general position in the
prescribed order. We now have two systems of closed walks. Repeated
traversals within one system are counted with multiplicity.

Outside \(\Delta\) the only possible meetings between the two systems
are crossings between the two arms from a single contact. These arms
have distinct remote ends, and no other common graph vertex outside
the disk since their column visits each vertex once. Each selected
arm occurs just once. If \(\epsilon_j\) is the intersection parity
of the two arms of contact \(j\) outside \(\Delta\), the exterior
parity is therefore \(\sum_j\epsilon_j\xi_j\eta_j\).

A minus chord crosses the plus chords modulo two as many times
as there are selected plus exits between its ends. Equivalently,
add the numbers of later selected plus exits at the two ends of
that chord, modulo two. If \(\delta_j\) indicates that the minus
exit comes first in pair \(j\), the interior parity is
\[
        \sum_{j<l}\xi_j\eta_l+\sum_j\delta_j\xi_j\eta_j .
\]
The two parities add to zero by the closed-walk parity rule.
Interchange \(\xi,\eta\) and add the two identities. All diagonal
terms disappear, leaving \(\sum_{j\ne l}\xi_j\eta_l=0\).
Both vectors have even total sum, so
\[
 \xi\cdot\eta
   =\Big(\sum_j\xi_j\Big)\Big(\sum_l\eta_l\Big)
      -\sum_{j\ne l}\xi_j\eta_l=0 .
\]
The dot product is nondegenerate. Hence \(V\subseteq V^\perp\)
gives \(2\dim V\le t\), which together with \eqref{eq:rank} proves
the lemma.
\end{proof}

\subsection{Two cuts of the end rows}

Take distinct rows \(A,I,Z\) in that positive cyclic order, with
\(F_I\) defined as in Section~\ref{sec:faces}. At a set of contacts
on \(I\) follow each column backwards to \(A\) and forwards to \(Z\).
These paths are the minus and plus arms, respectively. Discard a
contact if its minus arm crosses \(Z\) or its plus arm crosses \(A\).
Neither arm has a graph vertex on the opposite end row. On the
surviving contacts form a simple graph in which two contacts are
adjacent when the minus arm of one crosses the plus arm of the other.

For distinct rows let
\[
       e_{IJ}=(k_{IJ}-2)_+,\qquad
       f_{IJ}=k_{IJ}-e_{IJ}=2\ind{k_{IJ}>0}.
\]
Define
\begin{equation}\label{eq:cuts}
\begin{aligned}
 g_0&=2+e_{AI}+e_{IZ}+2k_{AZ},\\
 g_1&=2+k_{AI}+k_{IZ}+2e_{AZ}.
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:local}
The independence number of the graph on surviving contacts is at
most \(\min(g_0,g_1)\). If \(W_0\) bounds the number of discards
and \(V_0\) bounds the number of graph edges, then the original
number \(s\) of selected contacts satisfies
\begin{equation}\label{eq:local}
          s\le W_0+\frac{k+1}{2}g_\tau+\frac{V_0}{k}
          \qquad(k\in\mathbb Z_{\ge1},\ \tau\in\{0,1\}).
\end{equation}
\end{lemma}

\begin{proof}
Fix a nonempty independent set. All its arm ends lie in \(F_I\).
If \(A\) meets \(I\), cut its parameter circle at the \(k_{AI}\)
crossings with \(I\). The resulting open arcs alternate in parity
relative to \(I\), so at most \(k_{AI}/2\) lie in \(F_I\). Keep
those containing selected ends. If \(A\) misses \(I\), keep its
entire circle. In both cases we have at most \(1+e_{AI}/2\) pieces.
The corresponding bound for \(Z\) is \(1+e_{IZ}/2\).

Cut the retained pieces on \(A\) also at their intersections with
the retained pieces on \(Z\). This adds at most \(k_{AZ}\) pieces.
No selected end is a cut point. The pieces now satisfy
Lemma~\ref{lem:parity}, since the discards ensure avoidance of the
opposite end row and independence ensures disjointness of opposite
arms from different contacts. Self-crossings within a piece and
intersections between pieces of the same sign are allowed.
The bound on the total number of pieces gives \(g_0\).

For the second bound put \(b=\ind{k_{AI}=0}+\ind{k_{IZ}=0}\).
If \(k_{AZ}>0\), there are at least two crossings of \(A\) with
\(Z\). Before the additional cuts, assign a distinct such crossing
to each of the \(b\) uncut circles. On each assigned circle remove
a tiny open parameter interval around its assigned crossing. The
remainder is connected and retains all selected ends. At most
\(k_{AZ}-b\) intersections still need to be cut, even if an assigned
point was already missing on the other row. This saves \(2b\) in
the bound of Lemma~\ref{lem:parity}. Now \(f_{AZ}=2\) and
\(f_{AI}+f_{IZ}=4-2b\), so \(g_0-2b=g_1\).
If \(k_{AZ}=0\), we already have \(g_0\le g_1\).

For the last assertion use the random-order proof of the Caro--Wei
bound. Among the \(t\) surviving vertices, those preceding all their
neighbors in a uniform random order form an independent set. A vertex
of degree \(\delta\) is selected with probability \(1/(1+\delta)\).
Consequently \(\sum_j(1+\delta_j)^{-1}\le g_\tau\).
For integral \(\delta\ge0\), the inequality
\((\delta-k)(\delta-k+1)\ge0\) gives
\[
                  \delta\ge 2k-\frac{k(k+1)}{1+\delta}.
\]
Summing yields \(2V_0\ge 2kt-k(k+1)g_\tau\). Add the discarded
contacts to obtain \eqref{eq:local}.
\end{proof}

When \(Z\) is disjoint from both \(A\) and \(I\), the choice
\(k=1,\ \tau=0\) costs just \(\max(2,k_{AI})\) in addition to
discards and graph edges. In this form the bound corresponds to
the two arrangement estimates in \cite[Lemmas~10 and~11]{GS}.
We will also need \eqref{eq:local} when none of the three rows
are disjoint.

\section{Allocating crossings on cyclic intervals}\label{sec:weights}

Let \(\Gamma\) be the simple graph on the rows in which two rows
are adjacent if they meet, and let \(N_\Gamma[I]\) be a closed
neighborhood. For distinct labels \(A,Z\), write \([A,Z)\) for
the positive cyclic interval starting at \(A\) and stopping just
before \(Z\). These labels are also exactly the bundles used going
positively from \(A\) to \(Z\). Write \([A,Z]\) when both ends
are included.

Glebsky and Salazar~\cite[Sections~2 and~4--6]{GS} choose a
predecessor using a complementary component and a successor disjoint
from both earlier rows. At contacts of whole columns we can make
this choice with arbitrary positive row weights. The use of bundle
labels will allow equality at half the total weight.

\begin{lemma}\label{lem:allocation}
Suppose every row has a contact and each \(F_I\) exists. Give each
row \(K\) a weight \(\omega_K>0\). Write \(\omega(L)\) for the sum
of the weights in \(L\) and \(\Omega\) for the total. If
\begin{equation}\label{eq:half}
       \omega\big(N_\Gamma[I]\cup N_\Gamma[A]\big)
                  \le\Omega/2\qquad\text{for all }I\ne A,
\end{equation}
then \(c\ge v(u-2)\).
\end{lemma}

\begin{proof}
For a contact vertex \(z\) on \(I\) take the nearest preceding row
\(A\) with \(z\in F_A\). Every row disjoint from \(I\) qualifies,
so \(A\) exists and each skipped row meets \(I\). It follows that
\([A,I]\subseteq N_\Gamma[I]\cup N_\Gamma[A]\). By \eqref{eq:half}
some row outside this union occurs going forward from \(I\) before
returning to \(A\). Let \(Z\) be the first such row. Then \(Z\) is
disjoint from \(I,A\) and
\begin{equation}\label{eq:interval}
 [A,Z)\subseteq N_\Gamma[I]\cup N_\Gamma[A],\qquad
                   \omega([A,Z))\le\Omega/2 .
\end{equation}
We will use the following consequence twice. Two intervals satisfying
\eqref{eq:interval} cannot cover the circle and share a label.
Their weights would sum to at least \(\Omega\) plus the positive
weight of the common label.

At \(I\) group the contacts by \(A\), which also fixes \(Z\).
Apply \eqref{eq:local} with \(k=1,\ \tau=0\) to every nonempty
group, using the actual numbers of discards and graph edges. Choose
one offending arm per discard and one witnessing crossing between
columns per graph edge. We bound the sum of the three contributions
to \eqref{eq:local}.

\smallskip
\noindent\emph{The term \(g_0\).}
It is two if \(A\) is disjoint from \(I\) and \(k_{AI}\) otherwise.
At most one disjoint predecessor is used at \(I\), since the nearest
disjoint predecessor qualifies for every contact there. A nonzero
\(k_{AI}\) is used at most once. The ordered pair determines the
group, and using the reversed pair would put both \([A,I]\) and
\([I,A]\) in the same union of closed neighborhoods, contrary to
\eqref{eq:half}. The total is at most \(2v+H\).

\smallskip
\noindent\emph{Crossings between columns.}
First note that on a fixed column the backward arms of its contacts
are edge-disjoint. If \(K\) is the preceding contact row on this
column, distinct from \(I\), then \(z\in F_K\) since the column
punctured at \(K\) lies there. Thus the backward arm at \(I\)
stops by the time it reaches \(K\). The assertion is immediate for
a column with just one contact.

For a chosen crossing let \(a\) be the bundle of the edge on the
backward arm and \(b\) that on the forward arm. The labels are
distinct since the ranges \([A,I)\) and \([I,Z)\) are disjoint.
Moreover \([a,b]\subseteq[A,Z)\). A use of the same crossing with
the roles reversed would put \([b,a]\) inside a second interval
satisfying \eqref{eq:interval}. The two intervals would cover the
circle and share \(a,b\). Thus the backward edge is determined.
By edge-disjointness it determines at most one contact and hence
one group. Within the group the two columns determine a single
graph edge. This accounts for at most \(J\) crossings.

\smallskip
\noindent\emph{Discards.}
A forward arm crossing \(A\) starts at \(z\in F_A\) and ends
on \(Z\subset F_A\). A backward arm crossing \(Z\) joins points
of \(I,A\subset F_Z\). Each chosen arm therefore crosses the
offending row at least twice, by parity.

Fix a row \(K\) and a column. At most one chosen forward arm on
this column can offend against \(K=A\), since the corresponding
backward arm uses the edge of bundle \(K\). Chosen backward arms
offending against \(K=Z\) are edge-disjoint. If the edge of bundle
\(d\) could be used in both roles, then \([K,d]\) would be
contained in the interval \eqref{eq:interval} with \(K=A\) and
\([d,K)\) in the one with \(K=Z\). Here \(d\ne K\) since the
forward arm starts strictly after \(A\). These intervals would
cover the circle and share \(d\), again impossible. Thus if this
mixed pair accounts for \(a>0\) discards, it has at least \(2a\)
crossings and contributes at least \(2a-1\ge a\) to \(E\).

Summing gives \(S\le 2v+H+J+E\). Consequently
\[
           c\ge U+H+J=uv-S+E+H+J\ge v(u-2).
           \qedhere
\]
\end{proof}

\begin{corollary}\label{cor:graph}
In a minimal counterexample we have
\begin{equation}\label{eq:aspect}
 m\le n\le\max\{m,\ 4\lfloor(m-3)/2\rfloor+3\}\le 2m-3 .
\end{equation}
All components \(F_I\) exist in both orientations. In each
orientation there are two rows \(I,A\) such that
\begin{equation}\label{eq:many}
 \#\{K\ne I,A: K\text{ meets }I\text{ or }A\}
                         \ge\lfloor v/2\rfloor-1 .
\end{equation}
In particular
\begin{equation}\label{eq:pairlower}
 X\ge 2(\lfloor n/2\rfloor-1),\qquad
 Y\ge 2(\lfloor m/2\rfloor-1).
\end{equation}
Each of the two intersection graphs has at most three connected
components.
\end{corollary}

\begin{proof}
We have \(c<N-2n\le v(u-2)\) in either orientation.
Whenever all \(F_I\) exist, unit weights must fail
\eqref{eq:half}. Removing \(I,A\) from a union of size greater
than \(v/2\) gives \eqref{eq:many}. Its left side is at most
\(d_I+d_A\) and at most the number of edges of \(\Gamma\).

Apply this first to red rows. When \(n>m\), \eqref{eq:contacts}
gives \(d_I,d_A\le\lfloor(m-3)/2\rfloor\), so
\(\lfloor n/2\rfloor\le 2\lfloor(m-3)/2\rfloor+1\).
This gives \eqref{eq:aspect}, including \(n=m\). Now every blue row
has at most \(\lfloor(n-1)/2\rfloor\le m-2\) blue neighbors and
therefore has a disjoint blue row. We may apply \eqref{eq:many}
to both colors, obtaining \eqref{eq:pairlower}.

Finally, give each row in a component of size \(j\) weight \(1/j\).
Each component has weight one. Two closed neighborhoods together
weigh at most two, so four or more components would imply
\eqref{eq:half}, contradicting Lemma~\ref{lem:allocation}.
\end{proof}

The components of \(\Gamma\) correspond exactly to those of the
union of the row images, since distinct components have disjoint
compact unions. For nonseparating circular arrangements the
component theorem of Adamsson and Richter~\cite[Theorem~16]{AdamssonRichter}
already gives the crossing bound at three components
(see also \cite[Section~8]{GS}). The weaker component conclusion
above suffices here. The unit weights also locate the pair in
\eqref{eq:many}, which is what gives the linear bound on \(n\).

\section{Two obstructions on six cycles}\label{sec:six}

Choose three rows and three columns. We keep the complementary
components established in Corollary~\ref{cor:graph}. In particular,
for each selected cycle its disjoint companions of the same color
lie in one component of its complement. The contacts witnessing
this property may be outside the selection. This hypothesis matters
even for circles. In the concentric drawing the middle of any three
blue circles separates the other two, and every mixed pair crosses
at most once.

We use a simple planar obstruction. Suppose that within each of
two families of three connected walks the images are pairwise
disjoint, and that each opposite pair has just one meeting, an
interior nonalternating meeting. Planarize the self-crossings and
split each mixed meeting into two vertices joined by a short edge,
putting the consecutive half-edges of each color at its own vertex.
On removing the nine short edges we have six disjoint connected
subgraphs. Contract a spanning tree of each, delete internal loops
and retain the short edges. This would give a plane \(K_{3,3}\).
Euler's formula would give five faces, each of length at least four
by simplicity, bipartiteness and the absence of bridges, whereas
the total face length is eighteen. The argument applies to closed
walks and to subpaths containing the meetings in their interiors.

Richter and Thomassen~\cite[Lemma~5 and the proof of Proposition~3]{RT}
use arcs free of the other curves and the \(K_{3,3}\) obstruction
for meshes of simple curves. In the next lemma the two complementary
parameter intervals of a walk can each contain self-crossings.
Parity will separate their images and allow all reductions to be
made simultaneously.

\begin{lemma}\label{lem:disjoint}
If the three rows are pairwise disjoint and the three columns are
pairwise disjoint, some mixed pair among the nine has \(x_{ij}\ge3\).
\end{lemma}

\begin{proof}
Suppose every \(x_{ij}\le2\) in the selection. If \(x_{ij}=2\),
the common vertex is nonalternating by parity. Separate the two
passages in a tiny disk at this vertex, keeping the two crossings.
Take all such disks disjoint and free of any other part of the six
walks. For each walk separately its new passage is related to the
old one by a homeomorphism of the disk fixed on the boundary.
Its companions of the same color miss the disk. Thus the property
that they lie in one complementary component is preserved.
If \(x_{ij}=1\), the common vertex is alternating and we treat it
as a transverse intersection. Each mixed pair now has either a
single nonalternating meeting or two transverse intersections.

For a pair \(P,T\) of the latter type, the two open intervals of
the parameter circle of \(P\) between its intersections with \(T\)
have opposite parities relative to \(T\). The two companions of
\(T\) lie in one component of the complement of \(T\). Both meet
\(P\), so all their meetings with \(P\) occur on just one of these
intervals. The other interval misses every third walk, as \(P\)
is disjoint from its own companions. Moreover its image misses the
image of the complementary open interval of \(P\), because the
parities are different. The same conclusions hold with \(P,T\)
interchanged.

Let \(D_{PT}\) be the union of the images of the two closed intervals
obtained by taking the closures of the intervals free of third walks,
one on \(P\) and one on \(T\). In the planarization of the six walks
this is a connected subgraph with exactly four outgoing half-edges.
At internal self-crossings all incident half-edges belong to
\(D_{PT}\) by the parity separation. At each of the two intersections
of \(P,T\) exactly two half-edges go out.

The subgraphs \(D_{PT}\) are pairwise disjoint. For pairs sharing
no walk this follows from avoidance of third walks and the absence
of triple points. On a shared walk neither chosen closed interval
contains an endpoint of the other, since such an endpoint meets
a third walk. The intervals are thus disjoint on the parameter
circle. Their images are disjoint too, by the separation from the
complementary open interval just proved and the absence of a third
passage at the endpoints.

Contract a spanning tree of each \(D_{PT}\) and delete its remaining
internal edges. These are plane operations, since a tree has a disk
neighborhood and the internal edges become loops. At the resulting
vertex continue each of the two walks on its own two outgoing
half-edges. Each contraction has collapsed one closed parameter
interval on each walk, missing all its other meetings. We still have
six closed walks disjoint within each color, and now each mixed pair
meets just once. Such a meeting cannot alternate, since perturbing
it would give odd intersection parity. This contradicts the planar
obstruction.
\end{proof}

\begin{lemma}\label{lem:heavy}
If all nine mixed pairs are contacts, two of the selected cycles
of the same color cross at least four times.
\end{lemma}

\begin{proof}
Suppose every same-color pair crosses at most twice. If rows \(P,T\)
cross twice, the three marked contact vertices on \(P\) all lie in
\(F_T\). Indeed, each of the three columns punctured at its contact
on \(T\) lies there. Of the two open intervals of \(P\) between
its crossings with \(T\), just one contains all three marks, by
parity relative to \(T\). A compact subarc of this interval contains
the marks in its interior and avoids \(T\).

Orient an abstract triangle on the rows cyclically and assign each
intersecting pair to the tail of its directed edge. No row receives
two assignments. On each assigned row keep the subarc just constructed
for its assigned pair, and keep each unassigned row in full. For
each intersecting pair one retained set misses the entire opposite
row. Thus the three retained sets are disjoint. Repeat for the
columns. The nine mixed meetings are unchanged and nonalternating,
again contradicting the planar obstruction.
\end{proof}

\subsection{The contact matrix}

Call a same-color pair \emph{heavy} if it crosses at least four
times. Each such pair uses at least two crossings beyond the first
two. There are at most \((R-X)/2\) heavy red pairs and \((B-Y)/2\)
heavy blue pairs. Put
\begin{equation}\label{eq:reduced}
             v'=n-(R-X)/2,\qquad u'=m-(B-Y)/2 .
\end{equation}
When both are at least three, delete one endpoint per heavy pair
from the rows and columns of the contact matrix, extending the
deletions arbitrarily to leave exactly \(v'\) red and \(u'\) blue
cycles. Only the matrix is restricted. At least \(S-N+v'u'\)
contacts remain, and by Lemma~\ref{lem:heavy} every three remaining
columns have at most two common contact rows.

In particular, for any lower bound \(S_0\le S\), write
\[
          (S_0-N+v'u')_+=d v'+b,\qquad 0\le b<v'
\]
with \(S_0\) integral. Then
\begin{equation}\label{eq:matrix}
          v'\binom d3+b\binom d2\le 2\binom{u'}3 .
\end{equation}
The same holds with \(v',u'\) interchanged and the quotient and
remainder recomputed. Indeed, if the retained row counts are \(w_i\),
then \(\sum_i\binom{w_i}3\) counts the common rows of column triples.
For a fixed sum it is minimized by counts differing by at most one,
since the successive increments are \(\binom{w_i}2\). This minimum
is nondecreasing in the sum. Here and below \(\binom ab=0\) for
\(0\le a<b\).

As a first application, the starting square \(m=n=3\) cannot be a
counterexample. There would be at most two crossings. If two distinct
cycles of one color meet, parity uses up both crossings, leaving all
nine mixed pairs as contacts with no heavy pair, contrary to
Lemma~\ref{lem:heavy}. Otherwise
Lemma~\ref{lem:disjoint} requires at least three crossings. We also
include this square in the calculation of Section~\ref{sec:small}.

\section{Disjoint triples and mixed multiplicities}\label{sec:triples}

Put
\[
 P=\#\{(i,j):x_{ij}\ge3\},\qquad
 h=\big(u-1-\lfloor\sqrt{1+2y}\rfloor\big)_+ .
\]
In particular \(E\ge2P\) and \(U\ge3P\). Fix three pairwise
disjoint rows. At least \(h\) distinct columns contain an entry
counted by \(P\) in these rows. Indeed, on the \(\ell\) columns
with no such entry the graph joining disjoint pairs is triangle-free
by Lemma~\ref{lem:disjoint}. A triangle-free graph with \(a\) edges
on \(\ell\) vertices has \(a\le\ell^2/4\). The degrees at the ends
of each edge sum to at most \(\ell\), so summing over edges and
applying Cauchy--Schwarz gives
\(4a^2\le\ell\sum_i \delta_i^2\le\ell^2 a\), where \(\delta_i\)
are the degrees in this triangle-free graph. Thus
\[
            y/2\ge\binom{\ell}{2}-\ell^2/4,\qquad
            \ell\le 1+\lfloor\sqrt{1+2y}\rfloor .
\]
We need both a lower bound on the number of disjoint triples and
an upper bound on the number using one specified row.

\begin{lemma}\label{lem:triples}
In either orientation write \(x=vd+b\), \(0\le b<v\), and set
\begin{align*}
 G&=v(v-1)(v-2)-3x(v-2)+2\big(vd(d-1)+2bd\big),\\
 L_*&=(v-1)(v-2)-\ind{u\le2v-5}x .
\end{align*}
Then \(L_*>0\) and
\begin{equation}\label{eq:finiteP}
               P\ge\left\lceil\frac{hG_+}{3L_*}\right\rceil .
\end{equation}
\end{lemma}

\begin{proof}
Let \(T\) count triples of pairwise disjoint rows. For a triple
inducing \(j\) edges of \(\Gamma\) we have
\(\ind{j=0}\ge1-j+\tfrac23\binom j2\), as the four right sides
are \(1,0,-1/3,0\). Each edge occurs in \(v-2\) triples and each
adjacent pair of edges in one triple. Summation gives
\begin{equation}\label{eq:triplecount}
 6T\ge v(v-1)(v-2)-3x(v-2)+2\sum_I d_I(d_I-1)\ge G ,
\end{equation}
where the last inequality balances the degrees of sum \(x\).

Each row \(I\) belongs to at most \(L_*/2\) disjoint triples.
The bound \(\binom{v-1}2\) is immediate. If \(u\le2v-5\), then
\eqref{eq:contacts} gives \(d_I\le\lfloor(u-1)/2\rfloor\le v-3\)
for every \(I\). The graph joining disjoint rows therefore has
minimum degree at least two. The \(d_I\) rows meeting \(I\) have
total degree at least \(2d_I\) in that graph, so at least \(d_I\)
disjoint pairs have an endpoint among those rows. None of these
pairs is incident to \(I\). There are a further \(v-1-d_I\)
disjoint pairs incident to \(I\). Subtracting both sets from
\(\binom v2-x/2\) leaves at most \(((v-1)(v-2)-x)/2\) pairs
completing a disjoint triple at \(I\). Here \(x\le v(v-3)\), so
\(L_*\ge2\).

Count incidences of disjoint triples with entries of multiplicity
at least three. Each entry occurs in at most \(L_*/2\) triples,
and each triple has at least \(h\) entries. Hence
\begin{equation}\label{eq:doublecount}
                  PL_*/2\ge hT\ge hG_+/6 ,
\end{equation}
which gives \eqref{eq:finiteP} by integrality.
\end{proof}

\begin{corollary}\label{cor:continuous}
For \(m\ge21\),
\begin{equation}\label{eq:continuous}
 \frac{E}{mn}\ge\frac23
 \left(1-\frac{2X}{n(n-2)}\right)_+
 \left(1-\frac1m-\frac{\sqrt{1+2Y}}m\right)_+ .
\end{equation}
\end{corollary}

\begin{proof}
Use red rows. Substituting \(\sum_I d_I^2\ge X^2/n\)
in \eqref{eq:triplecount} gives the factorization
\[
            6T\ge n(n-1-X/n)(n-2-2X/n).
\]
Since \(m\le n\) and \(n\ge21\), we have
\(L_*=(n-1)(n-2)-X\le(n-1-X/n)(n-2)\), with \(n-1-X/n>0\).
Using \(T\ge0\) when the last factor is negative gives
\[
          \frac{6T}{L_*}\ge
             n\left(1-\frac{2X}{n(n-2)}\right)_+ .
\]
Now \(E\ge2P\ge4hT/L_*\) by \eqref{eq:doublecount}. Dropping
the floor in the definition of \(h\) proves the assertion.
\end{proof}

\section{Summing over cyclic intervals}\label{sec:sums}

Lemma~\ref{lem:allocation} used a separate choice of interval at
each group of contacts. We now fix the lengths of both arms and
sum \eqref{eq:local} over all centers. We allow intervals longer
than half the circumference, so we must count the multiplicity
of every crossing in this sum.

A test consists of integers \(p,q\ge1\), \(s=p+q<v\),
\(k\in\{1,2\}\) and \(\tau\in\{0,1\}\). For each \(i\in\mathbb Z_v\)
use
\[
                   A=i-p,\qquad I=i,\qquad Z=i+q .
\]
Apply Lemma~\ref{lem:local} to all contacts at \(I\). Take \(W_0\)
to count all crossings of \(Z\) with column edges in bundles
\([A,I)\) and of \(A\) with column edges in bundles \([I,Z)\).
Each discard requires at least one of these crossings on its own
column. Take \(V_0\) to count all crossings between distinct columns
with one edge in each of the two bundle ranges. Each graph edge
has a different pair of columns, so this is an upper bound as
required.

\subsection{The four coefficients}

Add the sums for \((p,q)\) and \((q,p)\), taking two copies even
when \(p=q\). For an integer \(d\) define the following functions
for this test.
\begin{equation}\label{eq:kernels}
\begin{aligned}
 \alpha(d)&=\ind{d=p}+\ind{d=q},\\
 E_0(d)&=(k+1)\big(\alpha(d)+2\ind{d=s}\big),\\
 F_0(d)&=(k+1)\big(\tau\alpha(d)+2(1-\tau)\ind{d=s}\big),\\
 G_0(d)&=(2/k)\max\{0,\min(p,q,d,s-d)\},\\
 W_*(d)&=\ind{p\le d<s}+\ind{q\le d<s}.
\end{aligned}
\end{equation}
For \(0\le d<v\) form the four arrays
\begin{equation}\label{eq:reflection}
\begin{aligned}
 \mathcal E_d&=E_0(d)+E_0(v-d),&
 \mathcal F_d&=F_0(d)+F_0(v-d),\\
 \mathcal G_d&=G_0(d)+G_0(v-d),&
 \mathcal W_d&=W_*(d)+W_*(v-1-d).
\end{aligned}
\end{equation}
Given a list of tests \(t\) with nonnegative integral weights \(b_t\),
sum the four arrays with those weights and take the maximum of
each resulting array. Thus, for example,
\(e=\max_{0\le d<v}\sum_t b_t\mathcal E_d^{(t)}\).
Write \(f,g,w\) for the other three maxima in order, and put
\[
              \lambda=2\sum_t b_t,\qquad
              C=2\sum_t b_t(k_t+1).
\]

\begin{lemma}\label{lem:sum}
For every such list and either choice of rows,
\begin{equation}\label{eq:sum}
         \lambda S\le Cv+e(H-x)+fx+gJ+wU .
\end{equation}
\end{lemma}

\begin{proof}
We compute all coefficients before taking maxima.

\smallskip
\noindent\emph{Row pairs.}
By \eqref{eq:cuts} we have
\[
 g_\tau-2=e_{AI}+e_{IZ}+2e_{AZ}
       +\tau(f_{AI}+f_{IZ})+2(1-\tau)f_{AZ}.
\]
Fix an ordered pair of rows at directed difference \(d\). Each
compatible position \((A,I),(I,Z),(A,Z)\) determines the center
uniquely. In one order of the lengths its excess \(e_{IJ}\) thus
has coefficient
\((k+1)(\alpha(d)+2\ind{d=s})/2\) by \eqref{eq:local}.
The swapped order gives the same coefficient. The multipliers
of \(f_{IJ}\) in the display give \(F_0(d)\) in the same way.
For an unordered pair add both directed differences, including
both when \(d=v-d\), since the two assignments to an ordered
position are distinct. Over all unordered pairs the excesses sum
to \(H-x\) and the \(f_{IJ}\) sum to \(x\).

\smallskip
\noindent\emph{Crossings between columns.}
Designate one edge as backward, of label \(a\), and the other as
forward, of label \(b\). Put \(d=(b-a)\bmod v\) in
\(\{0,\ldots,v-1\}\). Lifting the interval through an eligible
center \(i\) gives \(1\le i-a\le p\) and \(0\le b-i<q\).
Since \(s<v\), the two differences sum to \(d\). Thus \(i-a\)
ranges from \(\max(1,d-q+1)\) to \(\min(p,d)\), giving
\(\max\{0,\min(p,q,d,s-d)\}\) choices. The count is symmetric in
\(p,q\). Adding the two orders and dividing by \(k\) gives
\(G_0(d)\). Reversing the edge roles adds \(G_0(v-d)\).
Edges with equal labels give zero.

\smallskip
\noindent\emph{Mixed crossings.}
For a crossing of row \(K\) and an edge of bundle \(a\) set
\(d=(a-K)\bmod v\). When \(K=A\) we require \(p\le d<s\).
When \(K=Z\) we require \(v-s\le d<v-q\), equivalently
\(q\le v-1-d<s\). In each role \(K\) determines the center.
Swapping \(p,q\) and adding gives \(\mathcal W_d\). The shift
by one in its reflection comes from comparing a row with an edge
labeled by its initial row.

Each contact occurs once per order, and the constant is \(k+1\)
per center per order. After summing with weights, the remaining
multiplicities are nonnegative. Replacing each by the maximum
for its type gives \eqref{eq:sum}.
\end{proof}

For example, take \(v=5\), \(p=q=2\), \(k=1\). A crossing between
columns in bundles \(0,2\) occurs at centers \(1,2\) with bundle
\(0\) backward and at center \(4\) with bundle \(2\) backward.
Thus \(\mathcal G_2=6\) after both orders. A mixed crossing at
row \(0\) and bundle \(2\) occurs with \(0=A\) at center \(2\)
and \(0=Z\) at center \(3\), giving \(\mathcal W_2=4\).

\subsection{A check by counting all triples}

The multiplicities also admit a direct count when we sum once
over all positively ordered triples \((A,I,Z)\), before dividing
by \(k\). For a mixed crossing take the row to be \(0\) and the
bundle to be \(d\). When \(A=0\) we choose \(I\) from
\(\{1,\ldots,d\}\) and \(Z\) from \(\{d+1,\ldots,v-1\}\).
When \(Z=0\) we choose \(A\) from the first set and \(I\) from
the second. This gives \(2d(v-1-d)\) placements.

For two column edges take the backward label to be \(0\) and
the forward label \(d\), where \(1\le d<v\). For each center
\(1\le i\le d\), we have \(p\ge i,\ q\ge d-i+1,\ p+q\le v-1\).
The increments above the first two minima have sum at most
\(v-d-2\), giving \(\binom{v-d}2\) choices. The two directions
together give
\[
        d\binom{v-d}2+(v-d)\binom d2
                      =\frac{d(v-d)(v-2)}2 .
\]
Equal labels again give zero. In the weighted sums it is important
to add the contributions at each distance \emph{before} maximizing,
since different tests have their largest multiplicities at different
distances.

\subsection{Choosing the weights}

There are two ways to vary the price of an intersection in
Lemma~\ref{lem:sum}. Replacing \(k=1\) by \(k=2\) halves the
coefficient of a crossing between columns at the cost of increasing
the coefficient of \(g_\tau\) from \(1\) to \(3/2\). Changing
\(\tau\) leaves the excess terms unchanged but moves the charge
for the first two crossings of a row pair between the distance
\(p+q\) and the distances \(p,q\). In particular we can make
\(f\) substantially smaller than \(e\). Writing the row contribution
as \(eH-(e-f)x\) shows why this matters when many pairs intersect.

For fixed candidate tests, prescribing upper bounds on \(e,f,g,w\)
amounts to linear inequalities in their weights, one per distance
and type in \eqref{eq:reflection}. Common scaling clears denominators
for rational weights. We give explicit integer lists below, so only
the resulting inequalities need to be checked.

\section{Excluding the large dimensions}\label{sec:large}

\begin{proposition}\label{prop:large}
A minimal counterexample has \(m\le20\).
\end{proposition}

\begin{proof}
Suppose \(m\ge21\). We first obtain an upper bound on a positive
linear combination of \(E\) and \(\max(X,Y)\). This will compete
with the lower bound on \(E\) from disjoint triples.

\smallskip
\noindent\emph{The interval estimate.}
Use list \(L\) below in either orientation. Each half of the array
gives tests \((p,q,k,\tau)\) with weight \(b\).
\[
\begin{array}{ccccc|ccccc}
 p&q&k&\tau&b&p&q&k&\tau&b\\ \hline
 1&1&1&0&4 & 1&1&1&1&4\\
 1&2&1&0&3 & 1&2&1&1&4\\
 1&3&1&1&1 & 2&2&2&0&2\\
 2&3&2&0&4 & 3&3&2&0&2\\
 3&4&2&0&2 & 3&7&2&1&4\\
 4&6&2&1&4 & 5&5&2&0&4
\end{array}
\]
The functions in \eqref{eq:kernels} vanish outside \(1,\ldots,10\),
and \(W_*\) vanishes outside \(1,\ldots,9\). As \(v\ge21\), these
ranges miss their respective reflections in \eqref{eq:reflection}.
The sums before reflection are
\[
\begin{array}{c|rrrrrrrrrr}
d&1&2&3&4&5&6&7&8&9&10\\ \hline
\sum b E_0&48&70&72&34&48&24&24&0&0&72\\
\sum b F_0&26&24&26&24&24&24&24&0&0&24\\
\sum b G_0&54&60&60&58&54&46&36&24&12&0\\
\sum b W_*&24&23&24&24&24&24&24&24&24&0
\end{array}
\]
so \((\lambda,C,e,f,g,w)=(76,196,72,26,60,24)\).
Dividing \eqref{eq:sum} by two yields
\begin{equation}\label{eq:L}
                 38S\le98v+36H-23x+30J+12U .
\end{equation}

Choose the orientation for which \(x=\max(X,Y)\). Put
\((A_0,B_0)=(\rho n,m)\) for red rows and \((m,\rho n)\) for
blue rows. By \eqref{eq:budget},
\begin{equation}\label{eq:oriented}
     2H\le Q-A_0,\qquad 2J\le Q-B_0,\qquad H+J\le Q-D .
\end{equation}
Combining the first and third inequalities in \eqref{eq:oriented}
gives \(36H+30J=30(H+J)+6H\le33Q-30D-3A_0\).
Use \(S=Q+E\) and \(U=N-Q\) in \eqref{eq:L} to get
\[
      17Q+38E+23x\le12N+98v-30D-3A_0 .
\]
Next \(Q\ge2x+A_0\). For blue rows or a square we have
\(98v-20A_0=78m\). For red rows in a strict rectangle the
expression is \(38n\le76m\) by \eqref{eq:aspect}. Thus
\begin{equation}\label{eq:trade}
                 57x+38E\le12N+78m-60n-30 .
\end{equation}

\smallskip
\noindent\emph{The contribution of disjoint triples.}
Set
\[
        a=m/n,\qquad t=1/m,\qquad
        z=\min\{1-t,\sqrt{1+2x}/m\}.
\]
Then \(1/2\le a\le1\), \(0<t\le1/21\), \(0\le z\le1-t\)
and \(2x\ge m^2z^2-1\). We claim
\begin{equation}\label{eq:Ebound}
 \frac{38E}{N}\ge
             \left(\frac{76}{3}-28a^2z^2\right)(1-t-z).
\end{equation}
If \(z=1-t\) the right side vanishes. Otherwise
\(\sqrt{1+2Y}/m\le z\) and
\[
     \frac{2X}{n(n-2)}
       \le\frac{m^2z^2}{n(n-2)}
       \le\frac{21}{19}a^2z^2.
\]
Apply \eqref{eq:continuous} of Corollary~\ref{cor:continuous} to
the red rows, regardless of which orientation gave \eqref{eq:trade}.
Since \((76/3)(21/19)=28\)
and \(1-t-z\ge0\), dropping the first positive part gives
\eqref{eq:Ebound}.

Substitution into \eqref{eq:trade} and division by \(N\) yield
\[
 \frac{57}{2}az^2+\left(\frac{76}{3}-28a^2z^2\right)(1-t-z)
      \le 12+(78a-60)t-\frac{3}{2N}.
\]
Here \(m^2/N=a\), \(m/N=at\), \(n/N=t\) and
\(-30+57/2=-3/2\). Drop the last negative term and enlarge
\(78a\) to \(95a\) to make the next polynomial decreasing in
\(t\) at both endpoints of the \(a\)-interval. We obtain the
necessary inequality
\begin{equation}\label{eq:cubic}
 \Phi(a,t,z)=\frac{57}{2}az^2+
 \left(\frac{76}{3}-28a^2z^2\right)(1-t-z)
                  -12-(95a-60)t\le0 .
\end{equation}

\smallskip
\noindent\emph{Two supporting lines.}
For the actual \(t,z\), the function \(\Phi\) is concave in \(a\)
since \(1-t-z\ge0\). It suffices to prove positivity at \(a=1/2,1\).
At these endpoints its coefficient of \(t\) is
\(-\big(76/3-28a^2z^2+95a-60\big)\). The quantity in parentheses
is at least \(35/6\) and \(97/3\), respectively, by setting \(z=1\).
We may now lower bound the polynomial by substituting \(t=1/21\).
This last comparison is affine in \(t\) and remains valid even when
\(z>20/21\).

Write \(p_a(z)=\Phi(a,1/21,z)\). The cubic and quadratic coefficients
are \(28a^2\) and \(57a/2-(20/21)28a^2\), both positive for
the two values of \(a\). Hence \(p_a\) is convex on \(z\ge0\).
Its tangent lines at the indicated points are
\[
\begin{array}{c|c|c}
 a&r&p_a(r)+p_a'(r)(z-r)\\ \hline
 1/2&4/5&1577/2250+(6/25)z\\
 1&8/15&1263/875+(116/225)z .
\end{array}
\]
For a direct check, subtracting each line leaves
\(\big(57a/2+28a^2(2r-20/21+z)\big)(z-r)^2\).
Both lines are positive for \(z\ge0\), contradicting
\eqref{eq:cubic}.
\end{proof}

\section{The finite range and completion of the proof}\label{sec:small}

By Proposition~\ref{prop:large} and \eqref{eq:aspect} it remains
to treat
\begin{equation}\label{eq:dimensions}
       3\le m\le20,\qquad
       m\le n\le\max\{m,\ 4\lfloor(m-3)/2\rfloor+3\}.
\end{equation}
For odd \(m\) the upper endpoint is \(2m-3\) and for even \(m\)
it is \(\max(m,2m-5)\). This gives \(81+73=154\) pairs, with
\(n\le35\). The calculation includes \(m=n=8\) on the same
footing as the other squares.\footnote{The square \(C_8\square C_8\)
was also the subject of a preprint by Gu~\cite{Gu}. Zenodo retains
the archival citation after removal of the deposit on 23 September
2026.}

\subsection{The interval inequalities}

We use the lists in Table~\ref{tab:coefficients} in both orientations.
Their entries and weights are given at the beginning of
Appendix~\ref{sec:program}. No list is used for \(v<6\), and
both lists for \(v=9\) are imposed separately. The coefficients
follow from \eqref{eq:kernels}--\eqref{eq:reflection}, or by
counting the placements directly as in the appendix. In every
case \(2(\lambda+w)-e-g\ge0\). This allows us to eliminate \(R,B\)
from a necessary condition before enumerating either of them.

\begin{table}[htbp]
\centering
\caption{Coefficients in \eqref{eq:sum} for the finite range.}
\label{tab:coefficients}
\begin{tabular}{@{}clrrrrrr@{}}
\hline
List & \(v\) & \(\lambda\)&\(C\)&\(e\)&\(f\)&\(g\)&\(w\)\\ \hline
6  & 6  &20&40&36&16&20&15\\
7  & 7  &90&180&128&60&90&53\\
8  & 8  &30&60&40&18&30&16\\
9a & 9  &32&64&32&16&32&16\\
9b & 9  &42&86&66&22&42&20\\
10 & 10 &12&24&16&6&12&6\\
11 & 11 &24&50&24&10&24&11\\
12 & 12 &18&38&17&8&18&8\\
D & \(13,14,16\) &24&56&26&10&20&10\\
F & 15 and 17--35 &24&64&29&12&16&9\\
\hline
\end{tabular}
\end{table}

Fix \(m,n,X,Y\). Let \(P_0\) be the larger of the two lower bounds
in Lemma~\ref{lem:triples}, and put
\[
 a=\rho n,\qquad b=m,\qquad
 Q_0=\max\{2X+a,\ 2Y+b,\ X+Y+D\}.
\]
Thus \(Q\ge Q_0\) by \eqref{eq:budget}, so \(Q_0+2P_0\le N\)
is necessary. For each list introduce coefficients \(r,s,i,j\)
by
\[
\begin{array}{c|rrrr}
 \text{rows}&r&s&i&j\\ \hline
 \text{red}&e&g&f-e&0\\
 \text{blue}&g&e&0&f-e
\end{array}
\qquad
\begin{aligned}
 T&=\lambda+w,\\
 K&=Cv+wN+iX+jY-2\lambda P_0 .
\end{aligned}
\]
Since \(S\ge Q+2P_0\) and \(U=N-Q\), \eqref{eq:sum} gives
\begin{equation}\label{eq:linear}
                      TQ\le K+rR+sB .
\end{equation}
Both orientations are used even on the square, since \(X\) and
\(Y\) may differ.

Let \(\xi=Q-2R-a\) and \(\eta=Q-2B-b\). By \eqref{eq:budget}
they are nonnegative, with
\(\xi+\eta=2(Q-R-B)-a-b\ge2D-a-b\). Therefore
\[
  2rR+2sB=(r+s)Q-ra-sb-r\xi-s\eta
      \le (r+s)Q-ra-sb-\min(r,s)(2D-a-b).
\]
Using this in twice \eqref{eq:linear} and \(2T-r-s\ge0\)
gives the necessary condition
\begin{equation}\label{eq:projection}
     (2T-r-s)Q_0+ra+sb+\min(r,s)(2D-a-b)\le2K .
\end{equation}
This holds for every possible extension of the fixed parameters
to the crossing counts \(R,B\).

\subsection{Integer ranges and results}

For each pair in \eqref{eq:dimensions} take all even \(X,Y\)
in the ranges
\begin{equation}\label{eq:XY}
\begin{aligned}
 2(\lfloor n/2\rfloor-1)&\le X\le n\lfloor(m-\rho)/2\rfloor,\\
 2(\lfloor m/2\rfloor-1)&\le Y\le m\lfloor(n-1)/2\rfloor .
\end{aligned}
\end{equation}
The lower limits are \eqref{eq:pairlower}. The upper limits follow
by summing the degree bounds in \eqref{eq:contacts}, since \(X,Y\)
are the degree sums of the two intersection graphs. Keep a choice
if \(Q_0+2P_0\le N\) and every applicable \eqref{eq:projection}
holds. For each retained choice take every even \(R,B\) with
\begin{equation}\label{eq:RB}
          X\le R\le\lfloor(N-a)/2\rfloor,\qquad
          Y\le B\le\lfloor(N-b)/2\rfloor .
\end{equation}
These ranges follow from parity and \eqref{eq:budget}. Set
\[
      q=\max\{2R+a,\ 2B+b,\ R+B+D\},\qquad S_0=q+2P_0 .
\]
Then \(Q\ge q\) and \(S\ge S_0\). Require \(S_0\le N\) and
\begin{equation}\label{eq:finaltest}
                       Tq\le K+rR+sB
\end{equation}
for each list, by \eqref{eq:linear}. Finally compute \(v',u'\)
from \eqref{eq:reduced} and impose \eqref{eq:matrix} in both
orders at \(S_0\) whenever \(\min(v',u')\ge3\).

\begin{table}[htbp]
\centering
\caption{Successive counts for each \(m\). The first two numerical
columns count dimension pairs and choices of \((n,X,Y)\).
The next counts choices passing the preliminary inequalities.
The last three count extensions to \(R,B\), first all extensions,
then those passing the interval and matrix tests in succession.}
\label{tab:counts}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\hline
\(m\)&Pairs&Choices&Retained&Extensions&Intervals&Matrix\\ \hline
3 &1&4&3&8&3&0\\
4 &1&4&3&21&3&0\\
5 &3&49&24&238&69&0\\
6 &2&41&24&414&44&1\\
7 &5&445&20&1081&9&5\\
8 &4&440&3&292&1&0\\
9 &7&2256&3&697&2&2\\
10&6&2264&5&1390&1&0\\
11&9&7954&0&0&0&0\\
12&8&8112&0&0&0&0\\
13&11&21667&0&0&0&0\\
14&10&22109&0&0&0&0\\
15&13&50461&0&0&0&0\\
16&12&51600&0&0&0&0\\
17&15&103504&0&0&0&0\\
18&14&105704&0&0&0&0\\
19&17&195032&0&0&0&0\\
20&16&199132&0&0&0&0\\ \hline
Total&154&770778&85&4141&132&8\\ \hline
\end{tabular}
\end{table}

Table~\ref{tab:counts} gives the counts at each step. For instance,
the preliminary inequalities alone rule out \(11\le m\le20\).
Of the \(4141\) extensions in the remaining dimensions, \(132\)
pass the interval tests, including the requirement \(S_0\le N\).
The matrix inequalities leave precisely the eight tuples in
Table~\ref{tab:residual}. No component count has yet been used
to reject a tuple.

\begin{table}[htbp]
\centering
\caption{All tuples passing the two matrix tests. The last column
bounds the number of red components from below.}
\label{tab:residual}
\begin{tabular}{@{}rrrrrr|rr@{}}
\hline
 \(m\)&\(n\)&\(R\)&\(B\)&\(X\)&\(Y\)&\(S_0\)&\(n-X/2\)\\ \hline
 6&6&6&6&4&4&31&4\\
 7&7&4&4&4&4&35&5\\
 7&10&8&20&8&18&49&6\\
 7&11&8&20&8&18&51&7\\
 7&11&8&22&8&18&53&7\\
 7&11&8&24&8&18&55&7\\
 9&15&12&32&12&32&75&9\\
 9&15&12&34&12&32&77&9\\ \hline
\end{tabular}
\end{table}

The first row illustrates how the last two restrictions interact.
With \(m=n=6\) and \(X=Y=4\), both orientations give \(h=2\),
\(G=72\), \(L_*=16\), hence \(P_0=3\). For \(R=B=6\) we have
\(q=25\) and \(S_0=31\). Removing one row and one column leaves
at least \(31-11=20\) contacts in a \(5\) by \(5\) matrix. Thus
\eqref{eq:matrix} holds with equality at the lower bound,
\(5\binom43=2\binom53\). Yet the six red rows have just two
intersecting pairs.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A minimal counterexample must occur in \eqref{eq:dimensions} by
Corollary~\ref{cor:graph} and Proposition~\ref{prop:large}.
Its parameters therefore occur in Table~\ref{tab:residual}.
The red intersection graph has \(n\) vertices and \(X/2\) edges.
Adding an edge reduces the number of components by at most one,
so it has at least \(n-X/2\) components. Every entry of the last
column is at least four, contradicting Corollary~\ref{cor:graph}.
This proves the lower bound. The concentric drawing in
Section~\ref{sec:minimal} attains it.
\end{proof}

\clearpage
\appendix
\section{Verification of the finite calculation}\label{sec:program}

\subsection{Input lists and the two triple counts}

The following three code blocks, concatenated in order, form a
complete Python~3.9 or later program. They use only the standard
library. Each four-digit word encodes \(p,q,k,\tau\), in order.
A suffix \texttt{*b} gives weight \(b\), with default weight one.
For instance \texttt{2310*4} uses \((2,3,1,0)\) four times in
each of the two orders. The functions \texttt{triples} and
\texttt{matrix} implement \eqref{eq:finiteP} and \eqref{eq:matrix}.
The argument \texttt{holes} is \(N-S_0\), an upper bound on the
number of entries outside the contact set.

{\footnotesize
\begin{verbatim}
from math import comb, isqrt

# Each token gives p,q,k,tau and an optional weight after '*'.
lists = {
 '6':  '1110 1111*4 1210*2 1310*3',
 '7':  '1110*7 1111*9 1210*6 1211*10 1310*3 1311*2 2210*5 2211*3',
 '8':  '1110*2 1111*3 1210*2 1211*2 1310 1311 2210 2211 2310 2311',
 '9a': '1110*3 1111 1210*2 1211*2 1311*4 2310*4',
 '9b': '1110*3 1111*5 1210*3 1310 2210*3 2220 2311*5',
 '10': '1110 1111 1210 2210 2311 1511',
 '11': '1110*2 1111 1210*2 1211 1311 2210 1411 2310 3320 3410',
 '12': '1110 1111 1210 1310 2211 1410*2 2410 3421',
 'D':  '1110 1111*2 1210*2 1211 1310 2310 2320 3320 2621 4421',
 'F':  '1110 1111*2 1210 1221 1320 2220 2320 3321 2521 4420*2',
 'L':  '1110*4 1111*4 1210*3 1211*4 1311 2220*2 2320*4 '
       '3320*2 3420*2 3721*4 4621*4 5520*4'
}

def names(v):
    if v < 6:
        return []
    if v == 9:
        return ['9a', '9b']
    if v <= 12:
        return [str(v)]
    return ['D'] if v in (13, 14, 16) else ['F']

def triples(v,u,x,y):
    d,b = divmod(x,v)
    G = v*(v-1)*(v-2) - 3*x*(v-2) + 2*(v*d*(d-1)+2*b*d)
    L = (v-1)*(v-2) - (x if u <= 2*v-5 else 0)
    h = max(0,u-1-isqrt(1+2*y))
    assert L > 0
    return (h*max(0,G)+3*L-1)//(3*L)

def matrix(v,u,holes):
    if min(v,u) < 3:
        return True
    d,b = divmod(max(0,v*u-holes),v)
    return v*comb(d,3) + b*comb(d,2) <= 2*comb(u,3)
\end{verbatim}
}

\newpage
\subsection{Counting the coefficients from the bundle labels}

By cyclic translation we may fix one physical label at zero.
For an unordered row pair or a pair of bundle labels containing
zero, the sum of the two labels is the other label. For a mixed
crossing we fix the row at zero. The program goes through all
centers in both orders of the lengths. The three entries in
\texttt{slots} give the row pairs in \eqref{eq:cuts}, their
multipliers for the excess and the indicator for keeping their
first two crossings. The four arrays accumulate twice the local
coefficients to clear denominators. Thus this computation verifies
Table~\ref{tab:coefficients} directly from \eqref{eq:local},
independently of the distance formulas. At \(v=21\) it also checks
the coefficients of list \(L\) before the division in \eqref{eq:L}.

{\footnotesize
\begin{verbatim}
def coefficients(v, name):
    E, F, G, W = ([0]*v for _ in range(4))
    l = C = 0
    for token in lists[name].split():
        code, _, weight = token.partition('*')
        p, q, k, t = map(int, code)
        b = int(weight or '1')
        assert min(p,q) >= 1 and p+q < v and b > 0
        assert k in (1,2) and t in (0,1)
        l += 2*b
        C += 2*b*(k+1)
        for r, s in ((p,q), (q,p)):
            for i in range(v):
                a, z = (i-r) % v, (i+s) % v
                back = [j % v for j in range(i-r,i)]
                front = [j % v for j in range(i,i+s)]
                # One physical label is zero. All counts are doubled.
                slots = [(a,i,1,t), (i,z,1,t), (a,z,2,1-t)]
                for j, h, mult, keep in slots:
                    if 0 in (j,h):
                        E[j+h] += b*(k+1)*mult
                        F[j+h] += b*(k+1)*mult*keep
                for j in back:
                    for h in front:
                        if 0 in (j,h):
                            G[j+h] += b*(2//k)
                if a == 0:
                    for j in front:
                        W[j] += 2*b
                if z == 0:
                    for j in back:
                        W[j] += 2*b
    assert all(c % 2 == 0 for row in (E,F,G,W) for c in row)
    e,f,g,w = (max(row)//2 for row in (E,F,G,W))
    assert 2*(l+w) >= e+g
    print(name, v, l,C,e,f,g,w)
    return l,C,e,f,g,w

assert coefficients(21,'L') == (76,196,72,26,60,24)
cert = {v: [coefficients(v,j) for j in names(v)] for v in range(3,36)}
\end{verbatim}
}

\newpage
\subsection{Enumeration}

The two pairs of loops use \eqref{eq:XY} and \eqref{eq:RB}.
The variables \texttt{P}, \texttt{q0} and \texttt{S} denote
\(P_0,Q_0,S_0\). Each entry of \texttt{tests} is
\((T,K,r,s)\) for \eqref{eq:projection} and \eqref{eq:finaltest}.
The six counters are in the order of Table~\ref{tab:counts}.
Each printed tuple gives
the first seven columns of Table~\ref{tab:residual}.

{\footnotesize
\begin{verbatim}
def screen(m,n,count,left):
    N, D = m*n, 2*n+1
    rho = 1 if m == n else 3
    a, b = rho*n, m
    red = [(l+w,l,C*n+w*N,f-e,0,e,g) for l,C,e,f,g,w in cert[n]]
    blue = [(l+w,l,C*m+w*N,0,f-e,g,e) for l,C,e,f,g,w in cert[m]]
    count[0] += 1
    for X in range(2*(n//2-1), n*((m-rho)//2)+1, 2):
        for Y in range(2*(m//2-1), m*((n-1)//2)+1, 2):
            count[1] += 1
            P = max(triples(n,m,X,Y), triples(m,n,Y,X))
            q0 = max(2*X+a, 2*Y+b, X+Y+D)
            if q0+2*P > N:
                continue
            tests = [(T,c+i*X+j*Y-2*l*P,r,s)
                     for T,l,c,i,j,r,s in red+blue]
            if any((2*T-r-s)*q0 + r*a + s*b + min(r,s)*(2*D-a-b) > 2*K
                   for T,K,r,s in tests):
                continue
            count[2] += 1
            for R in range(X,(N-a)//2+1,2):
                for B in range(Y,(N-b)//2+1,2):
                    count[3] += 1
                    q = max(2*R+a, 2*B+b, R+B+D)
                    S = q+2*P
                    if S > N or any(T*q > K+r*R+s*B for T,K,r,s in tests):
                        continue
                    count[4] += 1
                    V, W = n-(R-X)//2, m-(B-Y)//2
                    if matrix(V,W,N-S) and matrix(W,V,N-S):
                        count[5] += 1
                        left.append((m,n,R,B,X,Y,S))

total, left = [0]*6, []
for m in range(3,21):
    count = [0]*6
    for n in range(m,max(m,4*((m-3)//2)+3)+1):
        screen(m,n,count,left)
    print(m,*count)
    total = [a+b for a,b in zip(total,count)]
print('Total',*total)
assert total == [154,770778,85,4141,132,8]
for row in sorted(left):
    print(*row)
    m,n,R,B,X,Y,S = row
    assert n-X//2 >= 4
\end{verbatim}
}

\section*{Acknowledgments}

\bibliographystyle{plain}
\bibliography{refs}
\end{document}